\documentclass[11pt,letterpaper]{amsart}
\usepackage[letterpaper,textwidth=6.45in,textheight=9.25in,centering]{geometry}
\usepackage{newtxtext,newtxmath}
\usepackage{booktabs}
\usepackage[bookmarksnumbered,hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\given}{\,\colon\,}

\title[Fermat's exact polygonal multiplicity problem]{Fermat's Exact Polygonal Multiplicity Problem}
\author[W. Howe]{Will Howe}
\email{\href{mailto:howew@purdue.edu}{howew@purdue.edu}}
\author[G. Huffman]{Grant Huffman}
\email{\href{mailto:huffma97@purdue.edu}{huffma97@purdue.edu}}
\author[J. Kohlmeyer]{Jensen Kohlmeyer}
\email{\href{mailto:jenwin@purdue.edu}{jenwin@purdue.edu}}
\author[L. Kruer]{Liam Kruer}
\email{\href{mailto:kruerl@purdue.edu}{kruerl@purdue.edu}}
\date{December 15, 2026}

\hypersetup{
  pdftitle={Fermat's Exact Polygonal Multiplicity Problem},
  pdfauthor={Will Howe, Grant Huffman, Jensen Kohlmeyer, and Liam Kruer},
  pdfsubject={Exact polygonal multiplicity and the least polygonal witnesses},
  pdfkeywords={polygonal numbers, Fermat, divisor function, natural density}
}

\begin{document}
\begin{abstract}
Let \(A(N)\) count the polygonal sequences of order at least three that contain \(N\). We prove that \(A(2^m)=\tau(m)-1\) for \(m\geq2\), where \(\tau\) is the divisor function. Thus \(2^{2^k}\) is polygonal in exactly \(k\) ways for every \(k\geq1\), answering a question posed by Fermat in 1641. We also prove that each positive multiplicity occurs with positive natural density and that the least integer \(L(k)\) of multiplicity \(k\) satisfies \(\log L(k)=O(k^2)\). An exact finite count gives \(L(28)=14\,189\,300\,403\,201\).
\end{abstract}
\maketitle

\section{Introduction}

In a letter to Fr\'enicle in 1641, Fermat asked for a number that is polygonal in exactly as many ways as prescribed \cite[Letter XLVIII, \S 9]{Fermat}. Fr\'enicle distinguished the versions with consecutive and unrestricted polygon orders \cite[Letter XLIX, \S\S 7--8]{Fermat}. We treat the unrestricted version, which is also recorded in OEIS sequence A177025 \cite{A177025}. Fermat returned to the problem in 1659 and asked in addition for the least such number \cite[Letter CI, \S 9]{Fermat}. Euler's divisor criterion for a given integer is described by Dickson \cite[Chap.~I]{Dickson}. Lucas discussed a reduction to prescribed remainders \cite[Chap.~V, Ex.~XII]{Lucas}.

For integers \(s\geq3\) and \(r\geq2\), let \(P_s(r)\) be the \(r\)-th \(s\)-gonal number. Put
\[
  T_r=\binom r2,\qquad P_s(r)=r+(s-2)T_r,\qquad
  A(N)=\#\{(s,r)\given P_s(r)=N\}\quad(N\geq3),
\]
where the pairs range over the indicated values of \(s\) and \(r\). Here \(s\) is the number of sides and \(r\) is the index. Each sequence \(P_s(r)\) is strictly increasing in \(r\), so \(A(N)\) counts distinct side counts.

\begin{theorem}\label{thm:main}
Let \(\tau(m)\) be the number of positive divisors of \(m\). For \(m\geq2\),
\[
 A(2^m)=\tau(m)-1.
\]
In particular, \(A(2^{2^k})=k\) for every integer \(k\geq1\).
\end{theorem}

\section{The divisor formulas}

We say that an index \(r\geq2\) occurs for \(N\) if \(P_s(r)=N\) for some \(s\geq3\). For each occurring index the order \(s\) is unique.

\begin{lemma}\label{lem:index}
An index \(r\geq2\) occurs for \(N\) if and only if
\begin{equation}\label{eq:progression}
 N\geq r+T_r\quad\text{and}\quad N\equiv r\pmod{T_r}.
\end{equation}
Equivalently, \(r(r+1)\leq2N\), \(r\mid 2N\), and \(r-1\mid 2(N-1)\).
\end{lemma}

\begin{proof}
Solving for \(s\) gives \(s=2+(N-r)/T_r\). This is an integer at least three exactly under \eqref{eq:progression}. The congruence in \eqref{eq:progression} is equivalent to \(r(r-1)\mid 2(N-r)\). Since \(r\) and \(r-1\) are coprime, this is equivalent to the two stated divisibilities.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Set \(N=2^m\). By Lemma~\ref{lem:index}, every occurring index has the form \(r=2^d\), where \(1\leq d<m\) because \(r<N\). The corresponding value of \(s\) would be
\[
  s=2+2\frac{2^{m-d}-1}{2^d-1}.
\]
Since \(2^d-1\) is odd and the fraction is positive, this gives an integer \(s\geq3\) precisely when \(2^d-1\mid 2^{m-d}-1\). Write \(m-d=qd+t\) with \(0\leq t<d\). Modulo \(2^d-1\), the numerator is congruent to \(2^t-1\), which lies in \([0,2^d-1)\). It vanishes precisely when \(t=0\), or equivalently \(d\mid m\).

The occurring indices therefore correspond bijectively to the positive proper divisors of \(m\). This proves the divisor formula. For \(m=2^k\) there are exactly \(k\) proper divisors, namely \(2^0,2^1,\ldots,2^{k-1}\).
\end{proof}

\begin{example}
For \(m=8\), the proper divisors are \(1,2,4\), giving indices \(2,4,16\) and the three representations
\[
  256=P_{256}(2)=P_{44}(4)=P_4(16).
\]
Also, \(15=P_{15}(2)=P_6(3)=P_3(5)\) also has multiplicity three.
\end{example}

\begin{theorem}\label{thm:odd}
Let \(m\geq1\), and write \(m=2^a u\) with \(u\) odd. Then \(A(2^m+1)=\tau(u)\).
\end{theorem}

\begin{proof}
Put \(N=2^m+1\). The index \(r=2\) always occurs. By Lemma~\ref{lem:index}, every other occurring index satisfies \(r-1\mid 2(N-1)=2^{m+1}\) and \(r<N\). Thus \(r=2^d+1\) with \(1\leq d<m\). For such \(r\), the factor \(2^{d-1}\) of \(T_r=2^{d-1}(2^d+1)\) divides \(N-r\). As \(N>r\), the index occurs exactly when the other factor \(2^d+1\) divides \(2^m+1\).

Write \(m=qd+t\) with \(0\leq t<d\). Modulo \(2^d+1\), the integer \(2^m+1\) is congruent to \((-1)^q2^t+1\). The absolute value of this representative is less than \(2^d+1\), and it is zero precisely when \(t=0\) and \(q\) is odd. Thus the indices \(r>2\) correspond to the odd divisors \(q>1\) of \(m\). Including \(r=2\) gives \(\tau(u)\).
\end{proof}

\section{Positive density for every multiplicity}

For a set \(S\) of positive integers, its natural density is the limit of \(X^{-1}\#(S\cap[1,X])\) when this limit exists.

\begin{theorem}\label{thm:density}
Fix an integer \(k\geq1\) and put
\[
 M=\lcm_{1\leq d\leq k}(2^d-1),\qquad D=2^kM.
\]
The set of integers with multiplicity \(k\) has natural density at least \(1/(8D^2)\). The same lower bound holds for the natural density of integers whose set of occurring indices is exactly \(\{2^d:1\leq d\leq k\}\).
\end{theorem}

\begin{proof}
By \eqref{eq:progression}, the integers at which \(r\) occurs are \(r+jT_r\) for \(j\geq1\). Thus, for any integer \(Y\geq2\),
\begin{equation}\label{eq:tail}
 \#\{N\leq X\given \text{some index }r>Y\text{ occurs for }N\}
 \leq \sum_{r>Y}\frac{X}{T_r}=\frac{2X}{Y}.
\end{equation}
Tests involving only indices \(r\leq Y\) are eventually periodic, since each of the progressions is eventually a full residue class. For \(Y\geq2^k\), the truncated tests for each of the two assertions in the theorem agree with the full tests outside the set in \eqref{eq:tail}. The difference between the upper and lower densities for either full test is at most \(4/Y\). Letting \(Y\) tend to infinity proves existence of both densities.

Consider the congruences
\begin{equation}\label{eq:class}
  N\equiv 2^{k-1}\pmod{2^k},\qquad N\equiv 1\pmod M.
\end{equation}
They specify one class modulo \(D\). For \(1\leq d\leq k\), the first congruence implies \(2^{d-1}\mid N-2^d\), and the second gives \(2^d-1\mid N-2^d\). Their product is \(T_{2^d}\), so all the desired indices occur for sufficiently large \(N\) in the class. The first congruence also ensures that \(2^k\) is the exact power of two dividing \(2N\).

Now choose \(Y=16D^2\). Within \eqref{eq:class}, exclude multiples of every odd prime \(p\leq Y\) with \(p\nmid M\). The Chinese remainder theorem gives the resulting set density
\[
 \frac1D\prod_{\substack{3\leq p\leq Y\\ p\,\mathrm{prime},\ p\nmid M}}
 \left(1-\frac1p\right)
 \ \geq\ \frac1D\prod_{\substack{3\leq j\leq Y\\ j\,\mathrm{odd}}}
 \left(1-\frac1j\right)
 \ \geq\ \frac1{D\sqrt Y}.
\]
For the last inequality, square the product and use
\((1-1/j)^2\geq(j-2)/j\). The product of \((j-2)/j\) over the indicated odd integers telescopes to \(1/(Y-1)\).

Primes dividing \(M\) already fail to divide \(N\) by \eqref{eq:class}. Therefore an occurring index \(r\leq Y\) has no odd prime factor, since \(r\mid 2N\). It must be one of the desired powers of two. Removing integers with an occurring index larger than \(Y\) costs at most \(2/Y\) in lower density by \eqref{eq:tail}. The remaining density is at least \(1/(D\sqrt Y)-2/Y=1/(8D^2)\).
\end{proof}

\section{The least witness}

For \(k\geq1\) define \(L(k)=\min\{N\geq3\given A(N)=k\}\), the sequence A063778 \cite{A063778}. Theorem~\ref{thm:main} guarantees that this minimum exists.

\begin{corollary}\label{cor:finite}
If \(\tau(e)=k+1\) and \(u\) is an odd positive integer with \(\tau(u)=k\), then
\[
 L(k)\leq B:=\min(2^e,2^u+1).
\]
In particular, one may take \(e=2^k\) and \(u=3^{k-1}\). The least witness is the smallest \(N\in[3,B]\) for which the number of progressions \(\{r+jT_r:j\geq1\}\) containing \(N\), counted over \(r+T_r\leq B\), is \(k\).
\end{corollary}

\begin{proof}
The bounds follow from Theorems~\ref{thm:main} and \ref{thm:odd}. By Lemma~\ref{lem:index}, each progression contributes precisely one to \(A(N)\) at each of its terms. Progressions starting above \(B\) contribute nothing on \([3,B]\).
\end{proof}

\begin{theorem}\label{thm:linnik}
As \(k\) tends to infinity, \(\log L(k)=O(k^2)\).
\end{theorem}

\begin{proof}
With \(M\) as in Theorem~\ref{thm:density}, choose the least prime \(p\) satisfying
\[
 2^{k-1}p\equiv1\pmod M,\qquad p\equiv-1\pmod{2^{k+1}}.
\]
The congruences define a reduced class modulo \(2^{k+1}M\), since \(M\) is odd. Linnik's theorem gives \(p\ll(2^{k+1}M)^C\) for an absolute constant \(C\) \cite{Xylouris}. The second congruence gives \(p\geq2^{k+1}-1>2^k\).

Put \(N=2^{k-1}p\). It satisfies \eqref{eq:class}, and \(p\geq2^k+1\) gives \(N\geq2^{k-1}(2^k+1)=2^k+T_{2^k}\). Thus all indices \(2^d\) for \(1\leq d\leq k\) occur by the congruence argument in Theorem~\ref{thm:density}. Every other divisor \(r\geq2\) of \(2N=2^kp\) is at least \(p>\sqrt{2N}\), which rules it out by Lemma~\ref{lem:index}. Hence \(A(N)=k\). Finally,
\[
 \log M\leq\sum_{d=1}^k\log(2^d-1)
 \leq \frac{k(k+1)}{2}\log 2,
\]
and the asserted bound follows from \(L(k)\leq N\).
\end{proof}

\section{The least witness of multiplicity twenty-eight}

\begin{theorem}\label{thm:28}
The least integer that is polygonal in exactly \(28\) ways is
\[
 L(28)=14\,189\,300\,403\,201.
\]
\end{theorem}

Write \(H=14\,189\,300\,403\,201\). OEIS A063778 records Donovan Johnson's lower bound \(4\cdot10^{12}<L(28)\) and Husnain Raza's upper bound \(L(28)\leq H\) \cite{A063778}. We establish equality by an exact count on \([3,H]\).

\begin{lemma}\label{lem:low}
At most \(19\) indices from \(2\) through \(80\) occur for any given \(N\).
\end{lemma}

\begin{proof}
If \(r\) and \(t\) both occur, then \(N\equiv r\pmod{T_r}\) and \(N\equiv t\pmod{T_t}\). Hence
\(\gcd(T_r,T_t)\mid r-t\). Call two distinct indices compatible when this divisibility holds.

Let \(c(S,j)\) count the pairwise compatible \(j\)-element subsets of a finite set \(S\). For \(S\ne\varnothing\), take its smallest element \(r\) and put
\[
 S'=S\setminus\{r\},\qquad
 S_r=\{t\in S'\given \gcd(T_r,T_t)\mid t-r\}.
\]
Splitting according to whether the subset contains \(r\) gives
\[
 c(S,j)=c(S',j)+c(S_r,j-1)\qquad(1\leq j\leq |S|),
\]
with \(c(S,0)=1\) and \(c(S,j)=0\) for \(j>|S|\). Starting at \(S=\{2,\ldots,80\}\), this recurrence gives \(c(S,19)=94\) and \(c(S,20)=0\). Any compatible set of more than \(19\) elements would contain a compatible \(20\)-element subset.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:28}]
The largest index with \(r+T_r\leq H\) is \(R=5\,327\,156\). For \(2\leq r\leq R\), write
\[
 F_r(x)=\max\left(0,\left\lfloor\frac{x-r}{T_r}\right\rfloor\right).
\]
Then \(F_r(x)\) counts the terms \(r+jT_r\leq x\) with \(j\geq1\), and \(F_r(n)-F_r(n-1)\) is the indicator that \(r\) occurs for \(n\).

Partition \([3,H]\) into consecutive groups \(G_g=[a_g,b_g]\) of at most \(16\) integers. Their endpoints and two counts are
\begin{align*}
 a_g&=16g+3,\qquad b_g=\min(H,16g+18)
    &&\left(0\leq g\leq\left\lfloor\frac{H-3}{16}\right\rfloor\right),\\
 C_g&=\sum_{r=81}^{R}\bigl(F_r(b_g)-F_r(a_g-1)\bigr),&
 \ell(n)&=\sum_{r=2}^{80}\bigl(F_r(n)-F_r(n-1)\bigr).
\end{align*}
For each \(n\in G_g\), the number of its occurring indices above \(80\) is at most \(C_g\). If \(A(n)\geq28\), Lemma~\ref{lem:low} therefore forces \(C_g\geq9\) and \(\ell(n)+C_g\geq28\).

The evaluation proceeds by accumulating \(C_g\) from the progression terms. For each \(81\leq r\leq R\) and \(1\leq j\leq F_r(H)\), add one to the entry with \(g=\lfloor(r+jT_r-3)/16\rfloor\). In every group with \(C_g\geq9\), retain the integers satisfying \(\ell(n)+C_g\geq28\) and evaluate their exact counts with the integer test in Lemma~\ref{lem:index}. The tally is in Table~\ref{tab:count}. To specify the ranges in the table, put \(h=2^{36}\). Each row with endpoints \(a,b\) uses the group numbers \(ah/16\leq g<bh/16\), subject to \(a_g\leq H\).

\begin{table}[ht]
\centering
\caption{Successive counts in the interval \([3,H]\).}\label{tab:count}
\begin{tabular}{@{}lrrr@{}}
\toprule
Range \([a,b)\) & Groups with \(C_g\geq9\) & Integers tested & Integers with \(A(n)\geq28\) \\
\midrule
\([0,52)\) & 23,817 & 1 & 0 \\
\([52,104)\) & 23,712 & 0 & 0 \\
\([104,156)\) & 23,760 & 0 & 0 \\
\([156,207)\) & 23,048 & 1 & 1 \\
\midrule
Total & 94,337 & 2 & 1 \\
\bottomrule
\end{tabular}
\end{table}

The final test yields just one integer, \(H\). Its occurring indices are
\begin{gather*}
 2,\ 3,\ 6,\ 9,\ 11,\ 14,\ 18,\ 21,\ 27,\ 33,\ 53,\ 66,\ 69,\ 86,\ 129,\ 161,\ 171,\ 198,\ 209,\\
 378,\ 513,\ 726,\ 801,\ 1089,\ 1161,\ 10241,\ 45657,\ 140481.
\end{gather*}
This list can also be checked by applying Lemma~\ref{lem:index} to the divisors of \(2H\), using
\[
 H=3^3\cdot 7^2\cdot 11^2\cdot 19\cdot 23\cdot 43\cdot 53\cdot 89.
\]
Thus \(A(H)=28\), and every integer in \([3,H-1]\) has multiplicity at most \(27\).
\end{proof}
\section*{Acknowledgments}
The authors used OpenAI's ChatGPT to assist with checking the mathematical arguments and preparing the exposition.

\end{document}